\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathptmx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{fancyhdr}

\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Mixed moments of gaps between reduced residues of primorials},pdfauthor={Muhamad Wakid}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\dd}{\,dt}
\newcommand{\D}{\Delta}
\allowdisplaybreaks[2]
\title{Mixed Moments of Gaps Between\\Reduced Residues of Primorials}
\author{Muhamad Wakid~\orcidlink{0009-0008-6274-778X}}
\date{December 2026}

\begin{document}
\maketitle
\thispagestyle{fancy}

\begin{abstract}
For a primorial $Q$ put $L=Q/\varphi(Q)$. Let $M_h$ be the cyclic mean product of gaps between reduced
residues at lag $h$, with each gap divided by $L$. For the forward
difference $\Delta$ and every fixed integer $j\ge0$ we prove
\[
 \Delta^j(M_h-1)=
 \frac{(-1)^{j+1}j!}{2L\,h(h+1)\cdots(h+j)}
 +O_{j,\varepsilon}\!\left(L^{-3/2+\varepsilon}(1+h)^{-(j+1)/2}\right)
\]
uniformly for $1\le h\le L/4$. In particular, the covariance is negative
up to $L^{1-\eta}$, strictly increasing up to $L^{1/2-\eta}$ and strictly
concave up to $L^{1/3-\eta}$ for each fixed $0<\eta<1/3$ and sufficiently
large $Q$. The variance of a normalized gap is
$1-\log(2\pi L)/L+O_\varepsilon(L^{-3/2+\varepsilon})$.
The proof integrates an unconditional estimate for interval counts.
It uses a signed third moment of the finite sieve and takes differences
inside Fourier inversion.
\end{abstract}
\noindent{\small\textbf{2020 Mathematics Subject Classification.}
Primary 11N37, Secondary 11N36, 11B05.}

\section{Introduction}
Poisson spacing statistics describe the limiting behavior of consecutive
integers coprime to a primorial. They leave open the size and sign of the
covariance between two gaps at a given lag. We determine its first
nonzero term and estimate its finite differences as the lag grows.

Let $Q=\prod_{p\le y}p$, $m=\varphi(Q)$ and $L=Q/m$. Write the positive
integers coprime to $Q$ in increasing order as $r_1,r_2,\ldots$, so that
$r_1=1$ and $r_{i+m}=r_i+Q$. Define the gaps $g_i=r_{i+1}-r_i$,
their normalizations $G_i=g_i/L$, and the cyclic mixed moments
\[
 M_h=\frac1m\sum_{i=1}^m G_iG_{i+h},\qquad C_h=M_h-1.
\]
The gap indices are read modulo $m$. Since $\sum_i g_i=Q$ over a period,
$C_h$ is the covariance at lag $h$ and $C_0$ is the variance. Put
$\D u_h=u_{h+1}-u_h$ and $\D^0u_h=u_h$. All limits are as $y\to\infty$.
All logarithms are natural.

\begin{theorem}\label{thm}
For every $\eps>0$,
\begin{equation}\label{diag}
 M_0=2-\frac{\log(2\pi L)}{L}+O_\eps(L^{-3/2+\eps}).
\end{equation}
For every fixed integer $j\ge0$, uniformly for integers $1\le h\le L/4$,
\begin{equation}\label{main}
 \D^j C_h=\frac{(-1)^{j+1}j!}{2L\,h(h+1)\cdots(h+j)}
 +O_{j,\eps}\!\left(L^{-3/2+\eps}(1+h)^{-(j+1)/2}\right).
\end{equation}
\end{theorem}

In particular, uniformly in the same range,
\begin{align}
 M_h&=1-\frac{1}{2hL}
       +O_\eps\!\left(L^{-3/2+\eps}(1+h)^{-1/2}\right),\label{off}\\
 M_{h+1}-M_h&=\frac{1}{2h(h+1)L}
       +O_\eps\!\left(L^{-3/2+\eps}(1+h)^{-1}\right).\label{inc}
\end{align}
Thus $L(M_2-M_1)\to1/4$.

\begin{corollary}\label{sign}
For fixed $j\ge0$ and $0<\eta<1/(j+1)$, one has
$(-1)^{j+1}\D^j C_h>0$ throughout $1\le h\le L^{1/(j+1)-\eta}$
for sufficiently large $y$.
\end{corollary}
\begin{proof}
This range lies in $[1,L/4]$ eventually. The relative error
in~\eqref{main} is
$O_{j,\eps}(L^{-1/2+\eps}(1+h)^{(j+1)/2})$.
Take $0<\eps<(j+1)\eta/2$.
\end{proof}

\subsection*{Relation to earlier work}
Hooley~\cite{H2,H3} studied spacings of reduced residues.
Granville and Kurlberg~\cite[Theorem~1 and the subsequent example in the preprint]{GK}
recover the Poisson spacing law by taking the nonzero classes at each
prime. Hausman and Shapiro~\cite{HS} studied the variance of the interval
count. Higher moments of that count were bounded by Montgomery and
Vaughan~\cite{MV}, with applications to powers of single gaps
described by Montgomery~\cite[Section~3]{M}. We use their even moment
bounds and the odd moment estimate of Bloom and Kuperberg~\cite{BK}.

Gallagher~\cite{G} derived a Poisson law for counts of primes under a
prime-tuples hypothesis. Freiberg~\cite[Theorem~1.2]{F} obtained a
conditional second-order formula for prime counts on the scale of the
mean spacing. Our approximating expression for the count probabilities
is the same after matching the means. We use the finite sieve and
binomial thinning argument of~\cite[Section~6.4, Proposition~6.7]{F}.
The coefficient extraction in the proof of~\cite[Theorem~6.1]{F} is
already uniform in the count for bounded means. Here we compare the
true count over a full primorial period with the thinned count in
total variation, allow the mean to grow to $L$, and estimate each
fixed order of differences before summing over lengths.
The arithmetic input for the correction is the centered pair sum
of Montgomery and Soundararajan~\cite{MS}.

In a question on Mathematics Stack Exchange, Velazquez~\cite{V}
proposed a correction to the prime-gap variance by integrating an
empty-interval approximation. Such an integration requires control
outside any fixed compact range of positive means. For reduced residues
we supply that control, and for a positive lag $h$ we integrate the
probability of exactly $h$ points. A related inverse-lag factor occurs
in the conjecture of Lemke Oliver and Soundararajan~\cite[Conjecture~1.4
of the preprint]{LOS} for the residue classes of two primes at prescribed
index separation. The statistic here concerns products of gaps.
The sequence of reduced residues includes composites, and our conclusions
give no asymptotic for consecutive prime gaps.

\section{From gaps to interval counts}
For a uniformly chosen residue $a$ modulo $Q$ and an integer $H\ge1$, put
\[
 N(H)=\#\{1\le i\le H:(a+i,Q)=1\},\qquad P_k(H)=\Prb(N(H)=k).
\]
The gaps are deterministic. The choice of the starting residue supplies
the probability measure in the following identity.

\begin{lemma}\label{count}
For integers $k\ge1$,
\[
 M_k=\frac1L\sum_{H\ge1}P_k(H),\qquad
 M_0=\frac1L+\frac2L\sum_{H\ge1}P_0(H).
\]
\end{lemma}
\begin{proof}
Take $1\le a\le Q$ and choose $i$ with $r_i\le a<r_{i+1}$.
For $H>0$, $N(H)=k$ if and only if
$r_{i+k}\le a+H<r_{i+k+1}$. For $k\ge1$ this gives $g_ig_{i+k}$
ordered pairs $(a,a+H)$. For $k=0$, the second endpoint must be
strictly greater than the first, giving $g_i(g_i-1)/2$ pairs.
Sum over $i$ and use $\sum_i g_i=Q$ and $mL^2=QL$.
\end{proof}

We shall take the $j$th difference in $k$ in this identity at $k=h\ge1$.
A difference in the count introduces an extra zero at the origin in
Fourier inversion. To retain the resulting decay in $h$, we will sum
the error only over lengths for which a count near $h$ is likely.

\section{The finite sieve and its moments}
Fix the nonnegative integer $j$ for the remainder of the proof and set
\[
 B=12+2j,\qquad z=L^{B+5},\qquad d=\prod_{p\le z}p,\qquad
 D=\frac{d}{\varphi(d)},\qquad q=\frac DL,\qquad \ell=\log(2L).
\]
Mertens' product theorem gives $L\sim e^\gamma\log y$, so eventually
$L^2<z<y$, $D\ll_j\ell$ and $q<1/4$. Also $d>L^2$ eventually by the
prime number theorem. Throughout Sections~3 and~4 we assume
$1\le H\le L^2$ and use
\[
 t=H/L,\qquad T=1+t.
\]
Let $W$ count the integers coprime to $d$ in $(a,a+H]$.
Given $W$, let $Z$ have the binomial distribution with $W$ trials
and success probability $q$. Write
$V=qW-t$ and $\mu_i=\E V^i$.

\begin{lemma}\label{couple}
The total variation distance between the laws of $N(H)$ and $Z$ is
$O(H^2/z)=O(L^{-B-1})$.
\end{lemma}
\begin{proof}
Condition on $a\bmod d$. By the Chinese remainder theorem the remaining
residues modulo $z<p\le y$ are independent and uniform. For each such
$p$, the $H$ positions are distinct modulo $p$. The set deleted by $p$
is empty with probability $1-H/p$ and equals each singleton with
probability $1/p$. Compare this with independent deletion at each
position with probability $1/p$. In the latter experiment the probability
of two or more deletions is at most $\binom H2/p^2$, and the change in
the empty-set probability is at most the same quantity by the first
two Bonferroni bounds. The sum of the absolute changes at the singletons is
$H(1-(1-1/p)^{H-1})/p\le H(H-1)/p^2$.

Couple the two experiments separately for each prime. The probability
of any disagreement is $O(H^2\sum_{p>z}p^{-2})=O(H^2/z)$. Under the
independent experiment each survivor of the sieve up to $z$ is retained
independently with probability $\prod_{z<p\le y}(1-1/p)=D/L$.
The bound is uniform in the conditioning.
\end{proof}

\subsection*{Inputs for the centered moments}
For a modulus $v$, let $W_v(H)$ be the count of integers coprime to $v$
in an interval of length $H$ with a uniform starting class modulo $v$.
Put $u=H\varphi(v)/v$. For fixed positive integers $b$ we use
\begin{align}
 \E |W_v(H)-u|^{2b}&\ll_b u+u^b,\label{mv}\\
 \big|\E (W_v(H)-u)^3\big|&\ll u\,(\log(2H))^c \label{bk}
\end{align}
for some absolute $c>0$. The first bound is due to Montgomery and
Vaughan~\cite{MV}, in the form recalled in~\cite[Section~1.1]{BK}.
The second is Theorem~1 of Bloom and Kuperberg~\cite{BK} at order
three, with $H=1$ immediate from the Bernoulli distribution. In both
bounds the centered sum in~\cite{BK} is divided by $v$, the number of
starting classes. In~\eqref{bk} the absolute value is outside the
expectation.

For $v=d$, $u=t/q$ and $V=q(W-u)$, these bounds give $\mu_1=0$ and
\begin{align}
 \E |V|^{2b}&\ll_b t q^{2b-1}+(tq)^b,\label{mom}\\
 \mu_2&\ll tq,\qquad |\mu_3|\ll tq^2\ell^c,\qquad
 \mu_4\ll tq^3+t^2q^2 .\label{lowmom}
\end{align}
In particular, Markov's inequality with $b=2B$ yields
\begin{equation}\label{exception}
 \Prb(|V|>\sqrt T)\le T^{-2B}\E |V|^{4B}
 \ll_j q^{2B}\ll_j L^{-B}.
\end{equation}
The signed bound on $\mu_3$ will allow us to expand one term further
than a bound by $\E|V|^3$ would permit at the same precision.

\subsection*{The arithmetic correction}
Put $A=2-\gamma-\log(2\pi)$. For distinct integers $a_1,a_2$ let
\[
 \Sg(\{a_1,a_2\})=\prod_p(1-\nu_p/p)(1-1/p)^{-2},
\]
where $\nu_p$ counts the classes represented by $a_1,a_2$ modulo $p$.
Write $\Sg_z$ for the product over $p\le z$. For each fixed $\delta>0$,
the ordered-pair sum in~\cite[equation~(16) of the preprint]{MS} is
\begin{equation}\label{pair}
 \sum_{\substack{1\le a_1,a_2\le H\\a_1\ne a_2}}
  (\Sg(\{a_1,a_2\})-1)
 =-H\log H+AH+O_\delta(H^{1/2+\delta}).
\end{equation}
The bound extends to $H=1$ by enlarging the constant.

\begin{lemma}\label{varlemma}
For $\delta>0$,
\begin{equation}\label{var}
 \mu_2-tq=-\frac{t}{L}(\log H+1-A)
  + O_\delta\!\left(\frac{H^{1/2+\delta}+H^2/z}{L^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
The Chinese remainder theorem gives
$q^2\E[W(W-1)]=L^{-2}\sum_{a_1\ne a_2}\Sg_z(\{a_1,a_2\})$
over the range in~\eqref{pair}. For $p>z>H$ the missing factor is
$1-1/(p-1)^2$, so the omitted product is $1+O(1/z)$ independently of
the pair. Since the full singular series are nonnegative and their
sum is $O(H^2)$ by~\eqref{pair}, replacing $\Sg_z$ by $\Sg$ in the sum
costs $O(H^2/z)$. Finally $\mu_2-tq=q^2\E[W(W-1)]-t^2$.
Subtracting $H^2$ from the number $H(H-1)$ of ordered pairs contributes
the extra $-H$ in the numerator.
\end{proof}

\section{A local estimate uniform in the count}
For $k\ge0$ put $f_k(t)=e^{-t}t^k/k!$ and use $f_k=0$ for $k<0$.
Then $f_k'=f_{k-1}-f_k$. For $t>0$ define
\begin{equation}\label{approx}
 F_k(t)=f_k(t)-\frac{t}{2L}(\log(Lt)+1-A)f_k''(t),
 \qquad e_k(H)=P_k(H)-F_k(H/L).
\end{equation}
Since $t^2f_k''(t)=f_k(t)((k-t)^2-k)$, the expression at $t=H/L$ is
\[
 f_k(t)\left\{1-\frac{\log H+\log(2\pi)+\gamma-1}{2H}
                       \big((k-t)^2-k\big)\right\}.
\]
This is the corrected Poisson expression in~\cite[Theorem~1.2]{F}
with count $k$ and mean $t$. We derive the following estimate for reduced
residues without assuming the corresponding assertion for primes.

\begin{lemma}\label{local}
For each fixed integer $j\ge0$ and each $\eps>0$, uniformly for
$1\le H\le L^2$ and integers $k\ge0$,
\begin{equation}\label{locbound}
 |\D^j e_k(H)|\ll_{j,\eps} L^{-3/2+\eps}T^{-(j+2)/2}.
\end{equation}
Here the difference acts on $k$.
\end{lemma}
\begin{proof}
Let $s=e^{i\theta}$, $w=s-1$, $r=|w|$ and
$\xi=q^{-1}\log(1+qw)$, using the branch given by the series at $1$.
As $q<1/4$ and $r\le2$, we have
\[
 |\xi|\ll r,\qquad
 \xi=w-qw^2/2+O(q^2r^3),\qquad
 \Re\xi=\frac{\log(1-q(1-q)r^2)}{2q}\le-3r^2/8 .
\]
The last inequality also holds for $\Re w=-r^2/2$. We will use an
absolute constant $\kappa>0$, which may decrease from line to line.

\smallskip\noindent\textit{Expansion in the centered mean.}
The generating function is
$\E s^Z=\E(1+qw)^W=\E e^{(t+V)\xi}$. Taylor's formula through order
three in the real variable $V$ gives
\begin{equation}\label{texp}
 \E s^Z=e^{t\xi}\big(1+\mu_2\xi^2/2+\mu_3\xi^3/6\big)
   +O_j\!\left(e^{-\kappa tr^2}r^4\mu_4+L^{-B}\right).
\end{equation}
Indeed the pointwise remainder is bounded by a constant times
$r^4|V|^4\sup_{0\le u\le1}|e^{(t+uV)\xi}|$. For $V\ge-t/2$ the
supremum is at most $e^{-3tr^2/16}$. For all $V$ it is at most one
because $t+V=qW\ge0$. If $t<1$ this latter bound is
$O(e^{-\kappa tr^2})$. For $t\ge1$,
\[
 \E\big[|V|^4\mathbf1_{\{V<-t/2\}}\big]
 \le (2/t)^{4B-4}\E |V|^{4B}
 \ll_j t^{5-4B}q^{4B-1}+t^{4-2B}q^{2B}\ll_j L^{-B}
\]
by~\eqref{mom}. This proves~\eqref{texp} while retaining the signed
third moment on the entire probability space.

\smallskip\noindent\textit{Expansion in the retention probability.}
Every point of the segment joining $w$ and $\xi$ has real part
at most $-3r^2/8$. Expanding along this segment yields
\begin{align*}
 e^{t\xi}&=e^{tw}(1-tqw^2/2)
       +O\!\left(e^{-\kappa tr^2}q^2(tr^3+t^2r^4)\right),\\
 \big|e^{t\xi}\xi^2-e^{tw}w^2\big|
       &\ll e^{-\kappa tr^2}q(r^3+tr^4).
\end{align*}
For the first line the quadratic remainder is bounded by
$O(e^{-\kappa tr^2}t^2|\xi-w|^2)$, and replacing $\xi-w$ in the
linear term costs $O(e^{-\kappa tr^2}tq^2r^3)$. For the second use
$|\xi^2-w^2|\ll qr^3$ and the first derivative bound along the same
segment. These estimates allow $tq$ to be large.

Multiply the second line by $\mu_2/2$ and apply~\eqref{lowmom}
to~\eqref{texp}. The cubic term costs $O(e^{-\kappa tr^2}tq^2\ell^c r^3)$,
and $tq^3r^4\ll tq^2r^3$ in the fourth moment term. Hence
\begin{align}
 \E s^Z&=e^{tw}\left(1+\tfrac12(\mu_2-tq)w^2\right)+\mathcal R,
 \nonumber\\
 |\mathcal R|&\ll_j e^{-\kappa tr^2}q^2\ell^c(tr^3+t^2r^4)+L^{-B}.
 \label{rem}
\end{align}

\smallskip\noindent\textit{Fourier inversion.}
For a series $\mathcal G(s)=\sum_{k\ge0}a_ks^k$ absolutely convergent
on the unit circle,
\[
 \D^j a_k=\frac1{2\pi}\int_{-\pi}^{\pi}
 \mathcal G(e^{i\theta})e^{-ik\theta}(e^{-i\theta}-1)^j\,d\theta .
\]
The extra multiplier has modulus $r^j$. For each fixed $\alpha\ge0$,
\begin{equation}\label{fourier}
 \int_{-\pi}^{\pi}e^{-\kappa tr^2}r^{\alpha+j}\,d\theta
 \ll_{\alpha,j} T^{-(\alpha+j+1)/2}
\end{equation}
by $r\asymp|\theta|$ and Gaussian scaling for $t\ge1$, with the
bounded integral sufficient for $t<1$. The contribution $E_{\mathcal R}$ of the
remainder in~\eqref{rem} therefore satisfies
\[
 |E_{\mathcal R}|\ll_j q^2\ell^c\big(tT^{-(4+j)/2}+t^2T^{-(5+j)/2}\big)+L^{-B}
 \ll q^2\ell^c T^{-(1+j)/2}+L^{-B}.
\]
Since $T\le1+L$ and $q\ll_j\ell/L$, we have
$q^2\ell^c\sqrt T\ll_j L^{-3/2}\ell^{c+2}$.

Next substitute~\eqref{var}. Its error multiplies $w^2e^{tw}/2$,
so~\eqref{fourier} with $\alpha=2$ bounds its contribution $E_{\rm pair}$ by
\[
 |E_{\rm pair}|\ll_{j,\delta}\frac{H^{1/2+\delta}+H^2/z}{L^2 T^{(3+j)/2}}
 \ll L^{-3/2+2\delta}T^{-(2+j)/2}
      +L^{-B-3}T^{-(3+j)/2}.
\]
Here $H^{1/2}\le L^{1/2}\sqrt T$, $H^\delta\le L^{2\delta}$ and
$H^2/(zL^2)\le L^{-B-3}$. Since $[s^k]w^2e^{tw}=f_k''(t)$,
the retained terms give $\D^j F_k(t)$. Replacing $Z$ by $N(H)$
costs at most $2^j$ times the distance in Lemma~\ref{couple}.
Taking $\delta=\eps/4$, absorbing the fixed logarithmic powers and
using $B=12+2j$ proves~\eqref{locbound}.
\end{proof}

\section{Summing over interval lengths}
\begin{lemma}\label{sum}
For every fixed integer $j\ge0$ and $\eps>0$, uniformly for $0\le h\le L/4$,
\begin{equation}\label{lone}
 \frac1L\sum_{H\ge1}|\D^j e_h(H)|
 \ll_{j,\eps} L^{-3/2+\eps}(1+h)^{-(j+1)/2}.
\end{equation}
\end{lemma}
\begin{proof}
First consider $H\le L^2$. The relevant lengths satisfy
\begin{equation}\label{window}
 |t-h|\le\sqrt T\,\ell^2.
\end{equation}
To see this, suppose~\eqref{window} fails. For large $L$ each nonnegative
index $h+i-a$, $0\le i\le j$, $0\le a\le2$, is then at distance
at least $x=\sqrt T\,\ell^2/2$ from $t$, and also from $t+V$ on the event
$|V|\le\sqrt T$. A Poisson or binomial variable $Y$ of mean $v$ satisfies
\[
 \Prb(|Y-v|\ge x)\le 2\exp\{-x^2/(2(v+x))\}.
\]
This follows by the exponential moment bound
$\E e^{u(Y-v)}\le \exp(v(e^u-1-u))$ and the usual Chernoff estimates
for the two tails. Both means under consideration are at most $2T$
on the indicated event. Thus $x^2/(v+x)\gg\ell^2$ as $T\ge1$.
For the thinned variable apply the inequality conditionally on $W$,
then use~\eqref{exception} and Lemma~\ref{couple}. For $F_{h+i}$
apply it to the Poisson terms in $f_{h+i}$ and $f_{h+i}''$,
recalling that the latter has a multiplier $O(\ell)$ for $1\le H\le L^2$.
Consequently $|\D^j e_h(H)|\ll_j L^{-B}$ off~\eqref{window},
at a total normalized cost $O_j(L^{1-B})$.

Within~\eqref{window}, write $u=\sqrt{1+t}$ and $v=\sqrt{1+h}$.
Then $|u-v|\le\ell^2$ and $u^{-1}\le(1+\ell^2)/v$ since $u\ge1$.
On the enclosing interval $|u-v|\le\ell^2$ the integral of
$(1+t)^{-1/2}$ with respect to $t$ is at most $4\ell^2$ by the
substitution $t=u^2-1$. Comparison with this integral for a decreasing
function gives
\[
 \frac1L\sum_{\substack{H\le L^2\\ |t-h|\le\sqrt T\,\ell^2}}
 T^{-(j+2)/2}
 \le \left(\frac{1+\ell^2}{v}\right)^{j+1}
      \left(4\ell^2+\frac1L\right).
\]
Apply Lemma~\ref{local} with $\eps/2$ and absorb the powers of $\ell$.

Finally, for $L^2<H\le Q$ we have $h+j\le t/2$ for large $L$.
Bound~\eqref{mv} with $v=Q$ and $b=B$ gives
\[
 \Prb(N(H)\le h+j)\le (2/t)^{2B}\E|N(H)-t|^{2B}\ll_j t^{-B}.
\]
For $H>Q$ each interval already contains at least $m$ points, so the event
is empty. The terms $F_{h+i}(t)$ for $0\le i\le j$ and $t>L$ are
$O_j((1+t^2)e^{-t/8})$ by the Poisson lower-tail bound.
Thus the normalized tail costs $O_j(L^{1-B})$, which is sufficient
for~\eqref{lone} throughout the stated range.
\end{proof}

\section{Quadrature and evaluation}
The mesh size in $t$ is $1/L$. To preserve the dependence on the lag
in Lemma~\ref{sum} we estimate derivatives of gamma densities.

\begin{lemma}\label{gamma}
For fixed integers $a\ge0$, $b\in\{0,1,2\}$ and all $n\ge0$,
\begin{equation}\label{gammaest}
 \int_0^\infty t^b |f_n^{(a)}(t)|\dd\ll_a(1+n)^{b-a/2}.
\end{equation}
\end{lemma}
\begin{proof}
For $a=0$ this follows from the first two moments and total mass of the
gamma density. Suppose $a\ge1$ and first take $b=0$. For large $n$
write $n+1=m_1+\cdots+m_a$ with $m_i\ge2$ differing by at most one.
The convolution of the $f_{m_i-1}$, extended by zero to the negative
half-line, is $f_n$ by the gamma convolution formula. Each factor
vanishes at zero and has an integrable first derivative, so one may take
one derivative on each factor without introducing a boundary mass.
Equivalently, differentiate the convolution in the sense of distributions
and restrict it to $(0,\infty)$. By unimodality and Stirling's formula,
\[
 \|f_{m_i-1}'\|_1=2\max_{t\ge0} f_{m_i-1}(t)\ll m_i^{-1/2}.
\]
The $L^1$ convolution bound proves~\eqref{gammaest} for $b=0$.
The finitely many small $n$ are covered by increasing the constant,
using ordinary derivatives on $(0,\infty)$. For $b=1,2$ apply
\[
 t f_n^{(a)}=(n+1)f_{n+1}^{(a)}-a f_n^{(a-1)}
\]
successively, omitting the last term when $a=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Let $n=h+j$. Since $\D^j f_h=(-1)^j f_n^{(j)}$, the composite
trapezoidal rule and~\eqref{gammaest} give
\begin{equation}\label{mesh}
 \frac1L\sum_{H\ge1}\D^j f_h(H/L)=
 \int_0^\infty\D^j f_h(t)\dd-\frac{\D^j f_h(0)}{2L}
 +O_j\!\left(L^{-2}(1+h)^{-(j+2)/2}\right).
\end{equation}
Indeed, the error after the endpoint correction is bounded by
$L^{-2}\int_0^\infty|f_n^{(j+2)}(t)|\dd/8$ by the integral remainder
on each mesh interval.

For the second term of~\eqref{approx} set
$J(t)=t(\log(Lt)+1-A)f_n^{(j+2)}(t)$ and $J(0)=0$. We claim that
\begin{equation}\label{meshj}
 \left|\frac1L\sum_{H\ge1}J(H/L)-\int_0^\infty J(t)\dd\right|
 \le\frac1L\int_0^\infty |J'(t)|\dd
 \ll_j \frac{\ell}{L}(1+h)^{-(j+1)/2}.
\end{equation}
The first inequality follows by integrating the difference from the
right endpoint on each mesh interval. For the second, on $t\ge1$
use $\log t\le\log L+t/L$. Writing $N_*=1+n$, we get from~\eqref{gammaest}
\begin{align*}
 \int_1^\infty |J'(t)|\dd
 &\ll_j \ell N_*^{-(j+2)/2}
       +L^{-1}N_*^{1-(j+2)/2}\\
 &\quad+\ell N_*^{1-(j+3)/2}
       +L^{-1}N_*^{2-(j+3)/2}
 \ll_j \ell N_*^{-(j+1)/2},
\end{align*}
since $N_*\ll_j L$. On $0<t<1$, each derivative of fixed order $a$
is a linear combination of $f_n,\ldots,f_{n-a}$. For $n\ge a$
its supremum is at most $2^a/(n-a)!$. This bound and the integrability
of $|\log t|$ give the same estimate, including bounded $n$ after
enlarging the constant. The function $J$ is absolutely continuous
on every compact interval including zero. The extra factor $1/(2L)$
in~\eqref{approx} makes the error in~\eqref{meshj} sufficient.

For $h\ge1$, the endpoint term in~\eqref{mesh} vanishes. Lemmas~\ref{count}
and~\ref{sum} and the two quadrature bounds therefore give
\[
 \D^j M_h=\D^j\int_0^\infty F_h(t)\dd
     +O_{j,\eps}\!\left(L^{-3/2+\eps}(1+h)^{-(j+1)/2}\right).
\]
Integration by parts gives
\[
 \int_0^\infty t f_h''(t)\dd=0,\qquad
 \int_0^\infty t\log t\, f_h''(t)\dd
   =\int_0^\infty \frac{f_h(t)}t\dd=\frac1h.
\]
The boundary terms vanish since $f_h(t)=O_h(t^h)$ at zero, including
$h=1$, and all terms decay exponentially at infinity. Thus the integral
of $F_h$ is $1-1/(2hL)$. Induction gives
$\D^j(1/h)=(-1)^j j!/[h(h+1)\cdots(h+j)]$, proving~\eqref{main}.

For $h=j=0$ the endpoint term in~\eqref{mesh} is $-1/(2L)$.
It cancels after doubling and adding $1/L$ in Lemma~\ref{count}.
Now $f_0''=e^{-t}$, so the two integrals with weights $t$ and $t\log t$
are $1$ and $\Gamma'(2)=1-\gamma$. Hence
\[
 M_0=2-\frac{\log L+2-\gamma-A}{L}+O_\eps(L^{-3/2+\eps}),
\]
which is~\eqref{diag}.
\end{proof}

\begin{corollary}\label{curv}
Put $X_i=G_i-G_{i-1}$ and $\Gamma_h=m^{-1}\sum_{i=1}^m X_iX_{i+h}$.
Then
\[
 \frac{\Gamma_1}{\Gamma_0}=-\frac12-\frac1{8L}
       +O_\eps(L^{-3/2+\eps}).
\]
Uniformly for $2\le h\le 1+L/4$,
\[
 \Gamma_h=\frac{1}{h(h^2-1)L}
       +O_\eps(L^{-3/2+\eps}h^{-3/2}).
\]
\end{corollary}
\begin{proof}
Cyclic invariance gives $\Gamma_0=2(M_0-M_1)=2+O(\log L/L)$,
$\Gamma_1+\Gamma_0/2=-\D M_1$ and $\Gamma_h=-\D^2 C_{h-1}$
for $h\ge2$. Apply~\eqref{inc} at $h=1$ and~\eqref{main} at $j=2$.
\end{proof}

\section{Numerical checks}
\subsection*{Full periods}
Let $S_h=\sum_{i=1}^m g_i g_{i+h}$. Then $M_0=mS_0/Q^2$ and
$L\D M_h=(S_{h+1}-S_h)/Q$. The entries below use integer sums before
rounding. One program lifts the residues modulo a primorial $Q$ to the
next primorial $pQ$ by scanning $r_i+bQ$ for $0\le b<p$ and deleting
multiples of $p$. For the corresponding recursion on cycles of gaps
see Holt and Rudd~\cite[Lemma~2.1]{HR}.

\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
$y$ & $m$ & $L$ & $M_0$ & $L\D M_1$ & $L\D M_2$ & $L\D M_3$\\
\midrule
7 & 48 & 4.3750 & 1.23211 & 0.41905 & $-0.19048$ & $-0.13333$\\
11 & 480 & 4.8125 & 1.27266 & 0.33074 & $-0.19221$ & 0.05541\\
13 & 5\,760 & 5.2135 & 1.30700 & 0.26147 & $-0.13919$ & 0.11096\\
17 & 92\,160 & 5.5394 & 1.33370 & 0.22154 & $-0.09644$ & 0.14876\\
19 & 1\,658\,880 & 5.8471 & 1.35702 & 0.19465 & $-0.05474$ & 0.17055\\
23 & 36\,495\,360 & 6.1129 & 1.37614 & 0.17905 & $-0.02030$ & 0.17653\\
29 & 1\,021\,870\,080 & 6.3312 & 1.39128 & 0.17077 & 0.00545 & 0.17457\\
31 & 30\,656\,102\,400 & 6.5423 & 1.40515 & 0.16579 & 0.02762 & 0.16855\\
\midrule
\multicolumn{3}{r}{Fixed-lag limits} & 2 & 0.25000 & 0.08333 & 0.04167\\
\bottomrule
\end{tabular}
\end{center}

A direct sieve checks all five products through $y=19$, and direct
enumeration of interval lengths checks Lemma~\ref{count} through $y=13$
for $0\le k\le4$. A segmented sieve checks the products at $y=23,29$.
At $y=29$ the exact sums are
\[
 (S_0,S_1,S_2,S_3,S_4)=(56\,988\,567\,316,\ 38\,543\,562\,440,\
 39\,648\,415\,600,\ 39\,683\,673\,344,\ 40\,813\,067\,036).
\]
For $y=31$ a separate program sieves translates of the period at $y=19$,
retaining five additional survivors to the right of every block for
the boundary products. The program reproduces all five sums at $y=29$
and checks the number and total length of the gaps at $y=31$.

\subsection*{Random blocks}
For a uniform $a\bmod Q$ take the $V_0=2^{24}$ positions in
$(a,a+V_0]$ and put
\[
 T_h(a)=\sum_{a<r_i\le a+V_0}g_i g_{i+h}.
\]
Continue sieving beyond the right endpoint until all required gaps are
known. By translation invariance $\E T_h=V_0 S_h/Q$, since each position
in the block has a uniform residue modulo $Q$. Thus $T_0/(V_0L)$ and
$(T_{h+1}-T_h)/V_0$ are unbiased estimators of $M_0$ and $L\D M_h$
under uniform sampling. Counting a gap by its left endpoint
avoids weighting it by its length.

A uniform start can be simulated by drawing one independent uniform
class for each prime divisor of $Q$ and sieving that class throughout
the block. After removing the even integers, either parity leaves
$V_0/2$ consecutive candidates on a lattice of step two. For each odd
prime a uniform deleted class is still uniform on this lattice.
This simulation includes every prime up to $y$ and uses no thinning
approximation.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$y$ & $L$ & $M_0$ & $L\D M_1$ & $L\D M_2$ & $L\D M_3$\\
\midrule
$10^3$ & 12.35 & 1.63275(2) & 0.2244(3) & 0.0911(3) & 0.0282(3)\\
$10^4$ & 16.42 & 1.70760(4) & 0.2309(5) & 0.0791(5) & 0.0344(5)\\
$10^5$ & 20.51 & 1.75584(6) & 0.2308(7) & 0.0767(8) & 0.0354(8)\\
$10^6$ & 24.61 & 1.78962(7) & 0.2295(10) & 0.0757(11) & 0.0370(10)\\
$10^7$ & 28.71 & 1.81467(8) & 0.2301(14) & 0.0754(14) & 0.0369(14)\\
$10^8$ & 32.81 & 1.83404(9) & 0.2308(17) & 0.0746(17) & 0.0386(18)\\
\bottomrule
\end{tabular}
\end{center}

Each entry after $L$ is the mean of $1\,024$ block estimates. Parentheses
give one estimated standard error in units of the last digit, obtained
by dividing the sample standard deviation across blocks by $32$.
The simulation uses MT19937-64 with seeds $20261219+b$ for
$0\le b<1024$ and rejection sampling for each residue class. A block
uses the same classes for primes shared by successive cutoffs, so
the rows are correlated. At $y=29$ and $31$ the eight estimates of the
four statistics differ from the full-period values by at most $1.34$
estimated standard errors.

Even at $y=10^8$ the estimate of $L\D M_1$ is about $0.019$ below
$1/4$. Sampling errors measure uncertainty about finite-period values,
whereas~\eqref{inc} describes a limit with an unspecified error constant.
The computations provide checks of the identities and illustrate slow
variation with $y$. No numerical estimate enters the proof.


\clearpage
\begin{thebibliography}{99}
\bibitem{BK} T.~F. Bloom and V. Kuperberg, \emph{Odd moments and adding fractions},
\href{https://doi.org/10.1112/plms.70068}{Proc. Lond. Math. Soc. (3)
\textbf{131} (2025), no.~1, e70068},
\href{https://arxiv.org/abs/2312.09021}{arXiv:2312.09021}.
\bibitem{F} T. Freiberg, \emph{Biases in the distribution of primes in short intervals},
\href{https://arxiv.org/abs/2609.33692}{arXiv:2609.33692} (2026).
\bibitem{G} P.~X. Gallagher, \emph{On the distribution of primes in short intervals},
\href{https://doi.org/10.1112/S0025579300016442}{Mathematika \textbf{23}
(1976), no.~1, 4--9}.
\bibitem{GK} A. Granville and P. Kurlberg,
\emph{Poisson statistics via the Chinese Remainder Theorem},
\href{https://doi.org/10.1016/j.aim.2008.04.001}{Adv. Math. \textbf{218}
(2008), no.~6, 2013--2042},
\href{https://arxiv.org/abs/math/0412135}{arXiv:math/0412135}.
\bibitem{HS} M. Hausman and H.~N. Shapiro, \emph{On the mean square distribution
of primitive roots of unity},
\href{https://doi.org/10.1002/cpa.3160260407}{Comm. Pure Appl. Math.
\textbf{26} (1973), no.~4, 539--547}.
\bibitem{HR} F.~B. Holt and H. Rudd, \emph{Eratosthenes sieve and the gaps
between primes}, \href{https://arxiv.org/abs/1408.6002}{arXiv:1408.6002} (2014).
\bibitem{H2} C. Hooley, \emph{On the difference between consecutive
numbers prime to $n$. II},
\href{https://doi.org/10.5486/PMD.1965.12.1-4.06}{Publ. Math. Debrecen
\textbf{12} (1965), 39--49}.
\bibitem{H3} C. Hooley, \emph{On the difference between consecutive
numbers prime to $n$. III}, Math. Z. \textbf{90} (1965), 355--364.
\bibitem{LOS} R.~J. Lemke Oliver and K. Soundararajan,
\emph{Unexpected biases in the distribution of consecutive primes},
\href{https://doi.org/10.1073/pnas.1605366113}{Proc. Natl. Acad. Sci. USA
\textbf{113} (2016), no.~31, E4446--E4454},
\href{https://arxiv.org/abs/1603.03720}{arXiv:1603.03720}.
\bibitem{M} H.~L. Montgomery, \emph{The combinatorics of moment calculations},
\href{https://doi.org/10.46298/hrj.2010.168}{Hardy--Ramanujan J. \textbf{33}
(2010), 2--22}.
\bibitem{MS} H.~L. Montgomery and K. Soundararajan,
\emph{Primes in short intervals},
\href{https://doi.org/10.1007/s00220-004-1222-4}{Comm. Math. Phys. \textbf{252}
(2004), nos.~1--3, 589--617},
\href{https://arxiv.org/abs/math/0409258}{arXiv:math/0409258}.
\bibitem{MV} H.~L. Montgomery and R.~C. Vaughan,
\emph{On the distribution of reduced residues},
\href{https://doi.org/10.2307/1971274}{Ann. of Math. (2) \textbf{123}
(1986), no.~2, 311--333}.
\bibitem{V} P. Velazquez, \emph{Does the short-interval correction to
Poisson imply that the variance of normalized prime gaps is
$1-(\ln\ln p+\ln 2\pi)/\ln p$?},
\href{https://math.stackexchange.com/q/5154392}{Mathematics Stack Exchange,
question 5154392}, 15 November 2026, accessed 19 December 2026.
\end{thebibliography}
\end{document}